\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.42in,textheight=9.22in,footskip=27pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{16,82,100}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Zixuan Wang},pdftitle={The four-bit cutoff for run-count optimality in the binary deletion channel}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\bits}{\log_2}
\newcommand{\DD}{D_{\mathrm{KL}}}
\newcommand{\gap}{\Delta_n}
\newcommand{\sectbreak}{\clearpage}
\allowdisplaybreaks
\title{The Four-Bit Cutoff for Run-Count Optimality in the Binary Deletion Channel}
\author{Zixuan Wang\\[2pt]{\small Westlake University}\\{\small\href{mailto:wangzixuan@westlake.edu.cn}{\texttt{wangzixuan@westlake.edu.cn}}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A simple input model for a finite binary deletion channel first chooses the number of runs and then chooses uniformly among words with that many runs. This model attains the maximum mutual information for blocks of at most three bits. We prove that it incurs a strictly positive loss at every larger block length and every deletion probability strictly between zero and one. The same conclusion holds whenever the indicators of adjacent bit changes are exchangeable. We compare four inputs under a common deletion experiment. Cancellation reduces the optimality conditions to inequalities for binomial entropies. Three such comparisons suffice from five bits onward. At four bits an additional calculation controls the one parameter where the first comparison vanishes. We give an explicit loss bound and rational enclosures at selected parameters. Lean verifies the cutoff and the explicit bound from five bits onward. The explicit four-bit bound has a separate hand proof.
\end{abstract}

\section{Introduction}
The words \(0001\) and \(0011\) have two runs each. Selecting a word uniformly given its run count forces these two probabilities to agree. At three bits, reversing the word and interchanging zeros and ones take \(001\) to every two-run word. At four bits, those operations preserve the unordered run lengths, so they cannot take \(0001\) to \(0011\). Could the maximizing distribution nevertheless satisfy all these extra equalities?

Khodaiemehr and Feng~\cite[Props.~1--3]{kf} study this restriction under the name \emph{optimized run distribution}. They prove optimality through length three, derive an exact output marginal, and give numerical comparisons with unrestricted optimization~\cite[Tables III--IV]{kf}. Their method reduces a problem with exponentially many input weights to one weight per possible number of runs. The reported gaps are small. Numerical comparisons leave open whether the restriction can ever be exact again.

We prove a converse for every finite length and every interior deletion probability. The distinction between symmetries of a channel~\cite{pernice,correia} and equalities at an optimizer matters here. Even an exact list of symmetry orbits allows different orbits to receive equal mass per word. Our argument uses the values of the row divergences to rule out simultaneous equality within all run classes. It does not single out a prescribed pair such as the one above.

The setting is a single block with observed boundaries. Our estimate weakens rapidly as the length grows. It gives no separation of asymptotic rates and no conclusion about a logarithmic correction to the unrestricted block information.

\sectbreak
\section{Statement and preliminaries}\label{prelim}
Each bit survives independently with probability \(0<p<1\). Write \(q=1-p\). For an input word \(x\) of length \(n\ge1\), let \(W_x\) denote the law of the surviving subsequence, including the empty word. Write \(Q_P=\sum_xP(x)W_x\) and \(I_n(P)=I(X;Y)\) for \(X\sim P,\ Y\mid X=x\sim W_x\). Information and divergence are in nats per block unless marked in bits.

Let \(k(x)\) count adjacent changes, with \(k(\varnothing)=0\), and set \(C_i=\{x\in\{0,1\}^n:k(x)=i\}\). A nonempty word has \(1+k(x)\) runs. Define
\[
 A_n=\max_P I_n(P),\qquad B_n=\max_{P\in\mathcal R_n}I_n(P),
\]
where \(\mathcal R_n\) consists of laws constant on each \(C_i\). Put \(\gap=A_n-B_n\). Call the changes exchangeable if the joint law of \(X_i\oplus X_{i+1}\), \(1\le i<n\), is invariant under every permutation of these indices.

\begin{theorem}\label{th}
Let \(P_*\) be the unique maximizing law. Its changes are exchangeable if and only if \(P_*\in\mathcal R_n\), equivalently if and only if \(A_n=B_n\). These conditions hold exactly for \(n\le3\). For every \(n\ge4\),
\begin{align}
 L&:=\max_{k(x)=k(z)}\bits\frac{P_*(x)}{P_*(z)}
       >\frac{q}{1000p},\label{L}\\
 \gap&>p^n\,2^{-n/p^{n-1}}
          \left(\frac{q\ln 2}{4000p}\right)^2.\label{loss}
\end{align}
Every input \(R\) with exchangeable changes satisfies \(I_n(R)\le B_n\).
\end{theorem}

In particular, drawing one flip probability per block and then generating independent changes at that probability cannot attain \(A_n\) for \(n\ge4\). The theorem allows dependence between the first bit and the changes. At \(p=0\) all inputs tie, and at \(p=1\) the uniform law is optimal.

\subsection{Optimality conditions}
We recall the argument of~\cite[Prop.~1]{kf}. Continuity on the compact simplex gives existence. The full traces have mass \(Q_P(x)=p^nP(x)\) for \(|x|=n\). Thus \(P\mapsto Q_P\) is injective. Strict concavity of output entropy and linearity of conditional entropy give uniqueness. If \(P_*(x)=0\), mixing in mass \(t\) at \(x\) increases output entropy by at least \(p^nt\ln(1/t)-O(t)\). Indeed, the new full trace alone gives that leading term, existing positive cells change by \(O(t)\), and other new cells contribute nonnegatively. This contradicts maximality since row entropy changes linearly.

Set \(Q=Q_{P_*}\), positive on every trace of length at most \(n\). Differentiation toward a point mass at \(x\) gives \(\DD(W_x\Vert Q)-A_n\le0\). The average derivative under \(P_*\) vanishes. Full support therefore gives
\begin{equation}\label{equal}
 \DD(W_x\Vert Q)=A_n\qquad\text{for every }x.
\end{equation}

\subsection{Exchangeable changes}
Uniqueness makes \(P_*\) invariant under complementation and reversal, hence so is \(Q\). A fixed change vector determines a pair \(\{x,\bar x\}\) of complementary words. Exchangeability is equivalent to constancy of \(P(x)+P(\bar x)\) on each \(C_i\). Averaging with the complemented law preserves these sums and cannot decrease information by concavity. The averaged law belongs to \(\mathcal R_n\). This proves the assertion for \(R\) and the equivalences by compactness and uniqueness. Through length three, each \(C_i\) is one orbit under complement and reversal~\cite[Prop.~2]{kf}.

\sectbreak
\section{A comparison of four inputs}
\subsection{Passing to shorter traces}
While~\cite[Prop.~3]{kf} gives a recursion for the marginal of any trace, here we need a symmetry property of that marginal. Deleting a uniformly chosen bit maps a measure constant on each change class to another such measure. To see this, insert one bit into a fixed nonempty shorter word, counting insertion positions with multiplicity. Each end allows increments \(0,1\) in the change count. An unequal internal edge allows \(0,0\) and an equal edge allows \(0,2\). Their numbers depend only on length and change count. The empty case is immediate. Iterating gives uniform subsequences at each length, and independent deletions mix these lengths.

Take \(\mu(x)=\min_{z\in C_{k(x)}}P_*(z)\). Linearity and positivity send \(\mu\le P_*\le 2^L\mu\) to the same inequalities on outputs. Since \(Q_\mu\) is constant at fixed length and change count,
\begin{equation}\label{transfer}
 \left|\bits Q(y)-\bits Q(z)\right|\le L
\end{equation}
for any such pair of traces. Full traces attain the maximum \(L\).

\subsection{The cancellation}
Use bits in this and the next two sections. Write \(h_j=H_2(\mathrm{Bin}(j,p))\), \(s_j=1-q^j\), \(g_j=s_j/p\), and
\[
 M(a,b)=h_a+h_b-h_{a+b},\quad D_j=M(1,j).
\]
In particular \(D_1=2pq\). Put \(E=pL/q\).
\begin{lemma}\label{test}
If \(a,b,c\) are positive integers with \(a+b+c=n\),
\begin{equation}\label{testeq}
 \left|\frac{M(a,c)}{D_1g_ag_c}
       -\frac{M(a,b)}{D_1g_ag_b}\right|\le E.
\end{equation}
\end{lemma}
\begin{proof}
Compare the following inputs, with signs \(+,+,-,-\) in row order from left to right,
\[
\begin{array}{ll}
 A=0^{a+b}1^c,& B=0^a1^b0^c,\\
 C=0^{a+c}1^b,& D=0^a1^c0^b .
\end{array}
\]
Use the same independent binomial survivor counts \(U,V,W\) from blocks of sizes \(a,b,c\) in each row. The row entropy for \(A\) is \(h_{a+b}+h_c\). For \(B\) it is \(h_a+h_b+h_c-q^b M(a,c)\). Indeed the trace reveals all counts if \(V>0\), and otherwise reveals only \(U+W\) and the fact that \(V=0\). Interchanging \(b,c\) gives the other two rows. The signed entropy sum is \(s_bM(a,c)-s_cM(a,b)\).

By~\eqref{equal} this equals the signed sum of expected surprisals \(-\bits Q(Y)\). If \(V=0\) or \(W=0\), the two positive traces and the two negative traces agree as multisets. If \(U=0\), reversal pairs them. Otherwise \(A,C\) have one change and \(B,D\) have two. All lengths agree, so~\eqref{transfer} bounds the absolute sum by \(2L\) on this last event. Hence
\[
 |s_bM(a,c)-s_cM(a,b)|\le 2s_as_bs_cL .
\]
Division by \(pD_1g_ag_bg_c\) gives~\eqref{testeq}.
\end{proof}

\sectbreak
\section{Three comparisons for five or more bits}
Let \(U_j=D_j/D_1\) and put
\[
 r=\tfrac32\bits 3-2,\qquad U_2=1+r .
\]
For the last identity, if \(X_0,\ldots,X_j\) are independent Bernoulli variables of parameter \(p\) and \(J_j=\sum_{i=0}^jX_i\), then
\begin{equation}\label{conditional}
 D_j=H_2(X_0\mid J_j)=\mathbb E\,h(J_j/(j+1)),
\end{equation}
where \(h\) is binary entropy in bits. The first equality follows by recovering the sum of the remaining bits from \(J_j,X_0\). The second uses exchangeability. Taking \(j=1,2\) gives the stated values.

Set \(k=n-2\ge3\). Apply Lemma~\ref{test} at \((1,1,k)\), \((1,2,k-1)\) and \((2,1,k-1)\). Since \(M(2,k-1)=D_{k-1}+D_k-D_1\), the quantities
\begin{align*}
 A&=U_k/g_k-1,\\
 B&=U_{k-1}/g_{k-1}-U_2/g_2,\\
 C&=(U_{k-1}+U_k-1)/g_{k-1}-U_2
\end{align*}
satisfy \(|A|,|B|\le E\) and \(|C|\le g_2 E\). The recurrence \(g_k=1+qg_{k-1}\) eliminates the two unknown higher entropies,
\[
 C-B-\frac{g_k}{g_{k-1}}A=q(1-U_2/g_2).
\]
As \(g_k/g_{k-1}\le g_2=1+q\), we obtain
\[
 E\ge\frac{q|q-r|}{g_2(1+2g_2)}
       \ge\frac{q|q-r|}{3(1+q)^2}.
\]
The integer bounds \(3^{53}>2^{84}\) and \(3^{200}<2^{317}\) give
\begin{equation}\label{r}
 20/53<r<151/400<0.38.
\end{equation}
For \(q\ge0.395\), the factors \(q/(1+q)\) and \((q-0.38)/(1+q)\) increase with \(q\). Therefore
\(E>0.395\cdot0.015/[3(1.395)^2]>0.001\).

For smaller \(q\), the first comparison alone suffices. The sequence \(D_j\) is nondecreasing, since conditioning on \(X_{j+1}\) in addition to \(J_{j+1}\) can only reduce the conditional entropy in~\eqref{conditional}, and gives \(D_j\). With \(u=pq\), grouping complementary counts in~\eqref{conditional} gives
\begin{align*}
 U_3&=2(1-2u)h(1/4)+3u>1.56,\\
 U_4&=\tfrac52(1-3u)h(1/5)+5u\,h(2/5)>1.66.
\end{align*}
To check these bounds, use \(h(1/4)=2-\tfrac34\bits 3\), \(h(1/5)=\bits 5-8/5\), \(h(2/5)=\bits 5-2/5-\tfrac35\bits 3\), \(5^{25}>2^{58}\) and \(3^{200}<2^{317}\). Both expressions are affine in \(u\), so the endpoints \(0,1/4\) suffice. If \(k=3\), then \(A>1.56/(1+0.395+0.395^2)-1>0.001\). If \(k\ge4\), then \(g_k\le1/p\) gives \(A>1.66(1-0.395)-1>0.001\). This proves~\eqref{L} for \(n\ge5\).

\sectbreak
\section{The exceptional parameter at four bits}
At \(n=4\), the test \((1,1,2)\) yields
\[
 |q-r|/(1+q)\le E .
\]
This bound vanishes at \(q=r\), so it gives little information nearby. Suppose \(E\le1/1000\). By~\eqref{r}, \((1000r-1)/1001\le q\le(1000r+1)/999\), hence
\[
 3/8<q<11/29,\qquad 3/5<t:=q/p<11/18.
\]

\subsection{Approximating the optimizer within each class}
Replace the probabilities in each \(C_i\) by the geometric mean of the smallest and largest probabilities there. Denote the resulting measure by \(F\), with per-word masses \(a,b,c,d\) in order of increasing change count. No normalization is needed. We have \(2^{-L/2}P_*\le F\le 2^{L/2}P_*\), hence the same bounds on \(Q_F\) relative to \(Q\). Consequently each score
\[
 S_x=p^{-4}\sum_{y:W_x(y)>0}W_x(y)\bits\frac{W_x(y)}{Q_F(y)}
\]
differs from \(A_4/(p^4\ln 2)\) by at most
\[
 \eta=\frac{L}{2p^4}\le\frac{t(1+t)^4}{2000}<\frac{1}{400}.
\]

\subsection{Counting embeddings}
Let \(e_x(y)\) count the embeddings of \(y\) as a subsequence of \(x\). For \(j=|y|\), write \(z_y=\sum_x F(x)e_x(y)\), so \(Q_F(y)=p^jq^{4-j}z_y\). The contribution to \(S_x\) is \(t^{4-j}e_x(y)\bits(e_x(y)/z_y)\) for positive counts. By enumeration the base-two logs of \(z_y\) at lengths two and three are
\begin{align*}
 R&=\bits(6a+8b+8c+2d),\\
 S&=\bits(10b+10c+4d),\\
 U&=\bits(4a+2b+2c),\\
 V&=\bits(5b+2c+d),\\
 W&=\bits(6c+2d).
\end{align*}
Here \(R,S\) correspond to zero and one change, and \(U,V,W\) to zero, one and two changes. For example, \(000\) occurs four times in \(0000\) and once in each word with a single one. Two such words have one change and two have two changes.

Let \(A,B,C,D,G\) denote the scores for \(0000,0001,0110,0101,0011\), respectively. Table~\ref{rows} gives the coefficients after removing terms common to all rows and the constant \(-\bits F(x)\). At length one the omitted output term is common by complement symmetry.

For instance, deleting one position from \(0001\) gives \(000\) once and \(001\) three times. This gives \(-U+3(\lambda-V)\) in the first column, where \(\lambda=\bits 3\). Keeping only two positions gives three copies each of \(00\) and \(01\), hence \(6\lambda-3R-3S\) in the next column.
\sectbreak
\begin{table}[!ht]
\centering
\caption{Coefficients of the scaled scores, \(\lambda=\bits 3\).}\label{rows}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccc@{}}
\toprule
 & \(t\) & \(t^2\) & \(t^3\)\\
\midrule
\(A\)&\(8-4U\)&\(6+6\lambda-6R\)&\(8\)\\
\(B\)&\(3\lambda-U-3V\)&\(6\lambda-3R-3S\)&\(3\lambda\)\\
\(C\)&\(2-2V-2W\)&\(4-2R-4S\)&\(4\)\\
\(D\)&\(-2V-2W\)&\(3\lambda-2R-4S\)&\(4\)\\
\(G\)&\(4-4V\)&\(8-2R-4S\)&\(4\)\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Incompatible score comparisons}
Write \(u\simeq v\) for \(|u-v|<1/50\) in the following four lines only. Take \(A-4B+3G,\ C-D,\ G-C,\ (B-G)/t\), respectively. Each linear combination has coefficients summing to zero and absolute sum at most eight (for \((B-G)/t\), this sum is \(2/t<10/3<8\)). Since \(8\eta<1/50\) and \(3\lambda=4+2r\), the table gives
\begin{align}
 \bits(a/b)&\simeq(4t+6t^2+4t^3)(1-2r),\label{ab}\\
 \bits(c/d)&\simeq2t-2rt^2,\label{cd}\\
 \bits(b/c)+2t(V-W)&\simeq2t(1+2t),\label{bc}\\
 t(R-S)+U-V&\simeq2r(1+t)^2.\label{last}
\end{align}
In particular the right sides retain \(r\) even when \(q\ne r\).

Using \(t<11/18\) and \(r>20/53\) in~\eqref{ab} gives \(\bits(a/b)<7/5\), hence \(a/b<8/3\). Equation~\eqref{cd} gives \(d<c\). If \(b\ge3c\), then \(5b+2c+d\ge2(6c+2d)\). Thus \(V-W\ge1\), and~\eqref{bc} forces \(\bits 3<4t^2+1/50<84/53\), impossible.

We now have \(b<3c\). It follows that \(6a+8b+8c+2d<2(10b+10c+4d)\), so \(R-S<1\). Also
\[
 2^{U-V}<\frac{38b/3+2c}{5b+2c}
          \le\frac{40}{17}<2^{5/4}.
\]
The left side of~\eqref{last} plus \(1/50\) is less than \(11/18+5/4+1/50<48/25\). The right side exceeds \(2(3/8)(1+3/5)^2=48/25\). This contradiction proves~\eqref{L} at four bits.

\section{From unequal masses to lost information}
Return to nats. For any input \(R\), averaging~\eqref{equal} under \(R\) and expanding the logarithms gives
\begin{equation}\label{kl}
 A_n-I_n(R)=\DD(Q_R\Vert Q)\ge p^n\DD(R\Vert P_*).
\end{equation}
The inequality retains only full traces after conditioning on length \(K=|Y|\). Since \(K\) is independent of \(X\), \(I(X;Y)=I(X;Y\mid K)\le H(Y\mid K)\le\mathbb E[K]\ln 2=np\ln 2\). Taking \(R\) concentrated at \(x\) in~\eqref{kl} gives the estimate of Information Theory Collaboration~\cite[Thm.~6(1)]{itc},
\[
 P_*(x)\ge\exp(-A_n/p^n)\ge 2^{-n/p^{n-1}}.
\]

For \(R\in\mathcal R_n\), choose \(x,z\) attaining \(L\) in~\eqref{L}. Since \(R(x)=R(z)\), at least one square-root mass differs from its optimal value by at least
\[
 \frac{\sqrt{P_*(z)}}{2}(2^{L/2}-1)
 >\sqrt{P_*(z)}\,\frac{q\ln 2}{4000p}.
\]
For \(u\ge0,v>0\), the quantity \(u\ln(u/v)-u+v\) is at least \((\sqrt u-\sqrt v)^2\), by \(\ln w\le w-1\) with \(w=\sqrt{v/u}\) and continuity at zero. Summing and using~\eqref{kl} at a maximizer over \(\mathcal R_n\) proves~\eqref{loss}, completing Theorem~\ref{th}.

\sectbreak
\section{Certified finite examples}
The explicit bound in~\eqref{loss} is conservative. To measure the effect at specific parameters we use the class certificate of~\cite[Prop.~1]{kf}. For a partition \(\mathcal C\) of the input words, let \(T\) be a positive trial law constant within each cell. For the optimum \(M_{\mathcal C}\) over such class-constant laws, allowing zero weights,
\begin{equation}\label{cert}
 I_n(T)\le M_{\mathcal C}\le
 \max_{C\in\mathcal C}\frac{1}{|C|}\sum_{x\in C}\DD(W_x\Vert Q_T).
\end{equation}
For any feasible \(P\), the mean row divergence under \(P\) is \(I_n(P)+\DD(Q_P\Vert Q_T)\). The right side of~\eqref{cert} bounds this average. We use singletons for \(A_n\) and run classes for \(B_n\). Subtracting opposite endpoints gives the enclosures in Table~\ref{numbers}.

\begin{table}[!ht]
\centering
\caption{Certified intervals in nats per block. Each entry in the last three columns is a lower endpoint. Add \(10^{-10}\) for the upper endpoint.}\label{numbers}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rcrrr@{}}
\toprule
\(n\)&\(p\)&\(A_n\)&\(B_n\)&\(\gap\)\\
\midrule
3 & \(1/2\)&0.7595556553&0.7595556553&0.0000000000\\
4 & \(1/2\)&0.9214456105&0.9212673401&0.0001782704\\
4 & \(0.62255625\)&1.2106680900&1.2106544687&0.0000136212\\
5 & \(1/2\)&1.0701644175&1.0697893292&0.0003750882\\
6 & \(1/2\)&1.2099919789&1.2093597816&0.0006321973\\
8 & \(1/2\)&1.4715557383&1.4699773147&0.0015784235\\
\bottomrule
\end{tabular}
\end{table}

For example, at four bits and \(p=1/2\), the loss lies between \(0.0001782704\) and \(0.0001782705\) nats per block. Dividing by \(4\ln 2\) gives about \(0.00006430\) bits per input bit. Both rates round to \(0.3323\) bits per input bit, as reported in~\cite[Table~IV]{kf}. The displayed precision hides the gap. The numerical tolerance reported in~\cite[Sec.~II]{kf} is finer than the gap. The other four-bit example uses an exact decimal close to \(1-r\). The theorem gives zero loss in the three-bit control.

Using \(A_n\le np\ln 2\) in place of \(A_n\le n\ln 2\) multiplies the lower bound in~\eqref{loss} by \(2^{nq/p^n}\). At \(n=4\) and \(p=1/2\) this factor is \(2^{32}\). Even so, the improved right side is only about \(4.37\times10^{-19}\) nats per block. The theorem certifies strict loss across the entire parameter range, while the intervals quantify it at selected points.

A floating-point search proposes positive integer weights, normalized by their sum. Starting uniformly on words, we multiply each class mass by the exponential of its mean row divergence in nats and renormalize. We round the resulting word probabilities after scaling by \(10^{14}\), with a minimum weight of one. The certificate only uses these integers. The verifier regenerates the channel by accumulating the two branches of every bit and uses rational bounds on logarithms. For an integer \(m=2^e v\) with \(1\le v<2\), set \(z=(v-1)/(v+1)\). Approximate \(\ln v\) by \(2\sum_{i=0}^{J-1}z^{2i+1}/(2i+1)\) with \(J=22\). The omitted tail lies between zero and
\[
 \frac{2z^{2J+1}}{(2J+1)(1-z^2)}.
\]
The same formula at \(z=1/3\) bounds \(\ln 2\). This procedure encloses the scores regardless of convergence of the search.

\sectbreak
\section{Scope and reproducibility}
The accompanying proof package, \href{https://github.com/xuAn-0v0/run-count-cutoff/releases/tag/v0.3.0}{\texttt{run-count-cutoff}}, starts with the recursive deletion channel. The declarations \texttt{main\_result} and \texttt{capacity\_separation} in \texttt{Rigidity.lean} establish the cutoff, positive loss for \(n\ge4\), and the explicit estimates for \(n\ge5\). The strict explicit loss is in \texttt{explicit\_loss}. At four bits the formal proof treats exact equality using \(q=r\). The quantitative four-bit argument above is a separate mathematical proof. A rational script checks its coefficients and numerical inequalities. The finite examples are also separate from Lean.

The formalization defines a word as a list of bits and enumerates the entire input alphabet. Its predicate for exchangeability compares the masses of complementary pairs. This is precisely the change-vector criterion in Section~\ref{prelim} for nonempty words. Its logarithms are natural, so the threshold corresponding to~\eqref{L} includes a factor of \(\ln 2\). The formalization uses one-sided inequalities to obtain~\eqref{equal} and does not assume a certificate from a numerical solver.

For the bound \(I_n(P)\le np\ln 2\), \texttt{ProbabilityBound.lean} compares each row to the reference law assigning mass \(\Pr(K=|y|)2^{-|y|}\) to \(y\). The row-to-reference likelihood ratio is at most \(2^{|y|}\). Averaging the row divergences gives the information plus a nonnegative output divergence. The resulting minimum probability estimate holds at every length.

The proof locates a discrepancy in relative masses. To obtain a useful bound for long blocks one would need to control how much probability lies on discrepant words, or exploit more trace lengths in~\eqref{kl}. The present estimate alone gives neither conclusion.

\section*{Collaboration and use of AI}
Zixuan Wang conducted this research in collaboration with OpenAI Codex, which generated the mathematical arguments, Lean formalization, numerical checks and manuscript drafts.

\medskip
\noindent{\small \copyright\ 2026 Zixuan Wang. This paper is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International} (CC BY 4.0).}

\end{document}